\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={Worst-Case Variance and Optimal Measurement Rates in Nested Bernoulli Rollouts},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Ch}{\mathrm{Ch}}
\newcommand{\ep}{\varepsilon}
\newcommand{\Z}{\mathcal Z}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\I}[1]{\mathbf 1\{#1\}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\risk}{\mathcal R}
\newcommand{\V}{\mathcal V}
\newcommand{\DK}{\mathcal E}
\newcommand{\T}{\mathsf T}
\newcommand{\abs}[1]{\lvert#1\rvert}
\setlist{itemsep=3pt,topsep=4pt}
\title{\vspace{-2.7em}Worst-Case Variance and Optimal Measurement\\Rates in Nested Bernoulli Rollouts}
\author{Ryan Saklad}
\date{December 2026\vspace{-.7em}}

\begin{document}
\maketitle
\begin{abstract}
In a nested rollout, each unit draws one random rank and enters treatment when the rollout rate reaches that rank. Which rates should be measured to estimate the full-adoption effect if the experiment must stop early? We assume a polynomial mean response, a common bound on variance, and arbitrary static interference. We choose rates and linear weights before assignment and require exactness for every polynomial up to the given degree. For fixed degree, number of rounds and terminal rate, the large-population minimax variance equals the minimum of a quadratic form in the absolute weights. The matrix is the correlation matrix of one unit's treatment indicators. For each fixed rule, a response tailored to its rates and weights can approach the bound while having zero mean and bounded variance at every rate. The minimum is attained even when competing schedules have colliding rates and diverging coefficients. For degree at least two or cap above one half, each additional measurement strictly reduces the limiting minimum. A four-unit calculation disproves exact optimality of shifted Chebyshev--Lobatto rates. With at least twice as many positive rounds as the degree, those rates are strictly suboptimal for all sufficiently large populations whenever the degree is at least two, or the degree is one and the cap exceeds one half.
\end{abstract}

\section{A measurement problem}

Suppose a trial can offer treatment to each participant with probability at most $q<1$. The target is the change in the population average if everyone receives treatment. Interference makes the treatment rate matter even for a participant whose own treatment does not change. A useful simplification is that the \emph{average} response under random assignment is a polynomial of known degree. A few measurements then suffice for unbiased extrapolation.

There is a further design choice. The experimenter can keep earlier participants on treatment as the trial expands. Nearby rounds will often see very similar assignments. How much can their errors cancel, and which rates make the best use of the dependence? The variance depends on a single response function evaluated repeatedly on nested assignments. An arbitrary positive semidefinite covariance matrix with its diagonal bounded can overstate what this mechanism permits.

Cortez-Rodriguez, Eichhorn and Yu \cite[Theorem~2]{cey} developed this nested Bernoulli design and its interpolation estimator under low-order interactions. The CausalSmith working paper CSWP-2026-004v2 \cite[\S\S2--4]{cs} subsequently obtained rate bounds for a broader covariance class with a polynomial mean restriction. Remark~1 in \S4.1 asks whether shifted Chebyshev--Lobatto rates attain the \emph{exact} minimax variance in a monotone Bernoulli rollout. We give a finite counterexample and derive a sharp design criterion for fixed degree and number of rounds as the population grows.

\subsection{Design and response class}

Take $n$ units with independent uniform ranks $U_l$ on $[0,1]$. At rate $t$ the assignment vector is $Z(t)=(\I{U_l\le t})_{l=1}^n$. A static response is a deterministic function $f:\{0,1\}^n\to\R$ of the current assignment. For example, it may be the average of potential outcomes $Y_l(z)$, each depending on all coordinates. Conversely, any $f$ is such an average by taking $Y_l=f$ for every $l$. The model allows no extra time trend, carryover or measurement noise. Write
\[
 m_f(t)=\E f(Z(t)),\qquad v_f(t)=\Var f(Z(t)),\qquad
 \tau_f=f(\mathbf 1)-f(\mathbf 0)=m_f(1)-m_f(0).
\]

Fix integers $1\le d\le k$ and $0<q<1$. Choose a schedule
$0=p_0<p_1<\cdots<p_k=q$ in advance. The cap $q$ bounds the probability of treatment, so the realized share can exceed $q$. Use the untreated baseline and the $k$ positive measurements to form
\begin{equation}\label{eq:rule}
 T_{p,w}=\sum_{i=1}^k w_i\bigl(f(Z(p_i))-f(\mathbf 0)\bigr),
 \qquad
 \W_d(p)=\left\{w\in\R^k:
     \sum_i w_i p_i^j=1,\quad 1\le j\le d\right\}.
\end{equation}
We optimize over weights exact on the entire space of degree-at-most-$d$ polynomials, as in \cite[\S2]{cs}. Expanding $m_f$ proves unbiasedness when $\deg m_f\le d$. Testing each monomial shows necessity for polynomial exactness. The set of such weights is nonempty. With $L_i$ the cardinal polynomials at the $k$ positive rates, take $w_i=L_i(1)/p_i$ and interpolate $x^{j-1}$ \cite[\S3.3(i)]{dlmf}. Only the mean needs to have degree at most $d$. In particular, an interaction of high order can have expectation zero at every rate.

Normalize the common variance cap to one. For a cap $v>0$, including $v=\sigma_0^2/n$, multiply each variance value below by $v$ by scaling the responses by $\sqrt v$. We use three nested classes of responses.
\begin{equation}\label{eq:classes}
 \begin{aligned}
 \Z_n&=\{f:m_f=0,\ v_f(t)\le 1\ \text{for all }0\le t\le 1\},\\
 \F_n(q)&=\{f:\deg m_f\le d,\ v_f(t)\le 1\ \text{for all }0\le t\le q\},\\
 \F_n(p)&=\{f:\deg m_f\le d,\ v_f(p_i)\le 1\ \text{for }1\le i\le k\}.
 \end{aligned}
\end{equation}
Thus $\Z_n\subseteq\F_n(q)\subseteq\F_n(p)$. The variance assumption in the CausalSmith working paper \cite[\S2]{cs} quantifies over every admissible schedule. For $k\ge2$, every interior rate can be observed, giving the middle class. For $k=1$ the measurement is at $q$ alone. The largest class permits a separate response for each schedule subject only to its measured variances. The smallest class is a source of lower bounds for the prescribed exact estimators, whose weights must remain in $\W_d(p)$.

Let $\risk(f;p,w)=\Var T_{p,w}$. For any choice $\mathcal A_n(p)$ between the smallest and largest classes, set
\[
 \V_n(p,w)=\sup_{f\in\mathcal A_n(p)}\risk(f;p,w),\qquad
 \V_n(p)=\inf_{w\in\W_d(p)}\V_n(p,w),\qquad
 \V_n^*=\inf_p\V_n(p).
\]
For each $n$, the experimenter fixes the schedule and weights before observing any assignments.

\subsection{Main results}

The covariance and correlation of two indicators of one unit are
\begin{align}
 K(s,t)&=\min(s,t)-st,\qquad D(t)=\sqrt{t(1-t)},\label{eq:bridge}\\
 R(s,t)&=\frac{K(s,t)}{D(s)D(t)}
         =\sqrt{\frac{s(1-t)}{t(1-s)}}\quad(0<s\le t<1),\label{eq:corr}
\end{align}
with $R(t,s)=R(s,t)$. Write $K_p,R_p$ for their matrices at the positive rates, and put
\[
 P(p,w)=|w|^\T R_p|w|,
\]
where $|w|$ takes absolute values coordinate by coordinate. A negative weight can contribute just as much as a positive one. The worst response can change sign as the treatment rate changes, even though it sees only the assignment vector.

\begin{theorem}[Limiting design criterion]\label{thm:value}
For every class in the stated range, $\V_n(p,w)\le P(p,w)$ for all $n,p,w$. Fix $d,k,q$ throughout. The first limit holds for each fixed $(p,w)$. The second fixes $p$ and optimizes the weights at each $n$. The third optimizes both rates and weights at each $n$.
\[
 \begin{aligned}
 \lim_{n\to\infty}\V_n(p,w)&=P(p,w),\\
 \lim_{n\to\infty}\V_n(p)&=\min_{u\in\W_d(p)}P(p,u),\\
 \lim_{n\to\infty}\V_n^*&=\min_{t,\ u\in\W_d(t)} P(t,u).
 \end{aligned}
\]
Both minima are attained on schedules with strictly increasing rates. For every number below the corresponding minimum, all sufficiently large populations admit, against each competing rule, a response in $\Z_n$ for which the estimator variance exceeds that number.
\end{theorem}

The first assertion about limits alone would allow the best schedule to escape the lower bound by moving with $n$. In particular, very close rates can have large weights of opposite signs. The proof passes a family of finite lower bounds to one common limiting design and only then increases the size of the test family.

Define the shifted Chebyshev--Lobatto schedule $p^\Ch$ by
\begin{equation}\label{eq:cheb}
 p_i^\Ch=\frac q2\left(1-\cos\frac{i\pi}{k}\right)
          =q\sin^2\frac{i\pi}{2k},\qquad 0\le i\le k.
\end{equation}

\begin{theorem}[When the shifted grid loses]\label{thm:grid}
Suppose $k\ge 2d$. If $d\ge2$ or $q>1/2$, then
\[
 \lim_{n\to\infty}\V_n(p^\Ch)>\lim_{n\to\infty}\V_n^*.
\]
In fact one fixed competing rule, even under $\F_n(p)$ at its own rates, beats every exact rule on $p^\Ch$ tested only against $\Z_n$, for all sufficiently large $n$. If $d=1$ and $q\le1/2$, every grid has limiting value $1/q^2$. For $\F_n(q)$ and the measured-rate class this last equality holds for every $n\ge1$.
\end{theorem}

Section~\ref{sec:finite} gives a separate, finite disproof of exact optimality for $n\ge4$, $d=1$, $k=2$, $q=12/23$. Section~\ref{sec:limit} proves Theorem~\ref{thm:value}. Section~\ref{sec:opt} identifies exactly when additional measurements are useful, and Section~\ref{sec:odd} finishes the proof of Theorem~\ref{thm:grid}. We make no claim of a complete classification for $d\ge2$ and $d\le k<2d$.

\subsection{Relation to previous work}

The use of polynomial interpolation under interference comes from
\citet{cey}. Their order restriction applies to individual potential outcomes, which implies a polynomial mean. The converse fails and matters here. In the examples below the mean is identically zero while the individual outcomes can have interactions of higher order. See also \citet{yu2022} for Bernoulli randomized estimation of total treatment effects under unknown network structure, \citet{cluster} for a two-stage design with clustering, \citet{xiong} for optimal staggered rollout timing under dynamic treatment effects rather than static interference, and \citet{borusyak} for a different minimax problem optimizing signal in linear spillover experiments.

The CausalSmith working paper and its companion archive \cite{cs,csrun} ask the question we answer and identify the distinction between a covariance envelope and actual nested assignment. Over their relaxed covariance class the worst variance is proportional to the square of the $\ell^1$ norm of all the weights, including the baseline weight. The shifted schedule achieves the minimax order for that criterion. The setup in \citet[\S2]{cs} leaves the joint assignment law unspecified, and the accompanying Lean formulation \cite{cslean} treats the exact covariance as a symbolic benchmark. We implement the monotone Bernoulli rollout of Remark~1 using the independent unit ranks of \citet[pp.~5--6]{cey}, shared across rounds. The baseline is then deterministic. A different optimizer under this law is consistent with the envelope rate bounds.

A separate CausalSmith research record \cite{csuniform} computes common-rank covariance for monomials, analyzes a coefficient ellipsoid under bounded interaction order, and exhibits a three-unit quadratic outcome for which moving a measurement away from the midpoint lowers the variance. That is an ordering for one response. In a minimax comparison, improving one response can leave a worse one. We give a lower bound for \emph{all} exact weights on one grid and an upper bound over \emph{all} admissible responses on the other, with a common round-variance restriction. That calculation and its different budget are important antecedents.

Optimal design for correlated observations has a long history. In particular,
\citet{dpz} and \citet{dkz} develop transformations of triangular covariance kernels, Brownian increments, signed weights and continuous-time regression design. These transformations go back to work of Doob and of Mehr and McFadden \cite{doob,mehr}. The kernel $K$ in \eqref{eq:bridge} is the Brownian bridge covariance. Our problem also has the structure of extrapolation design \cite{hoel,elfving}, with a distinctive absolute value inside the quadratic form. The matrix in that form emerges by taking a worst case over static responses to a prescribed randomization.

\section{Finite comparisons}\label{sec:finite}

\subsection{The correlation inequality}

For two rates $s\le t$, the possible treatment pairs of a single unit are
$(0,0),(0,1),(1,1)$ with probabilities $1-t,t-s,s$. This pair law is consistent simultaneously at all rates. An equivalent finite experiment draws, independently for each unit, its first treated round $i$ with probability $p_i-p_{i-1}$, or no treated round with probability $1-q$. Summing the masses of the appropriate prefixes gives the stated pair law.

\begin{lemma}[Tensorized correlation]\label{lem:correlation}
For arbitrary functions $f,g$ of the assignment and $s,t\in(0,1)$,
\[
  2\abs{\Cov(f(Z(s)),g(Z(t)))}\le
       R(s,t)\bigl(v_f(s)+v_g(t)\bigr).
\]
Consequently $\risk(f;p,w)\le v P(p,w)$ when $v_f(p_i)\le v$ for every observed $i$.
\end{lemma}

\begin{proof}
This is the arithmetic-mean form of Witsenhausen's product theorem
\cite{witsenhausen,kamath}. We give the argument for the binary law.
For one bit, the centered functions are multiples of the centered indicators. The result follows from their correlation and $2|ab|\le a^2+b^2$.

For several units condition on the two indicators of the first unit.
The conditional covariance concerns functions on one fewer unit, since the other ranks are independent of this pair. The induction bound, averaged over the first pair, uses the expected conditional variances. The covariance of the two conditional means satisfies the one-bit bound, since each conditional mean depends only on its own first indicator. The law of total variance gives the displayed inequality. Summing the absolute covariance bounds with factors $|w_iw_j|$ proves the last assertion.
\end{proof}

\subsection{One witness against every polynomial-exact fixed-weight rule}

Let $h$ be a statistic of $m$ other assignment bits, and use two additional units for a contrast
\begin{equation}\label{eq:test}
 f(z)=(z_1-z_2)h(z_3,\ldots,z_{m+2}).
\end{equation}
Unused units can be ignored. Denote the statistic on the auxiliary units at rate $t$ by $H_t$. Independence gives $m_f=0$ and
\begin{equation}\label{eq:testcov}
 \Cov(f(Z(s)),f(Z(t)))=2K(s,t)\E[H_sH_t],\qquad
 v_f(t)=2t(1-t)\E H_t^2.
\end{equation}

\begin{theorem}[Four units suffice]\label{thm:four}
Let $n\ge4$, $d=1$, $k=2$, $q=12/23$ and use the unnormalized variance cap $v=121269/800$. There is a single zero-mean response with $v_f(t)\le v$ for \emph{every} $t\in[0,1]$ that forces variance at least $1767491/3174$ on every exact rule at $(q/2,q)$. At $(1/2,q)$ the weights $(1/46,91/48)$ give variance at most $69608/125$ for every response satisfying the cap at just these two rates. The second bound is strictly smaller.
\end{theorem}

\begin{proof}
Use \eqref{eq:test} with $m=2$ and $h=19,15,20$ according as the auxiliary pair contains zero, one or two treated units. At rate $t$, the number treated in that pair is binomial. Writing $u=t-1/2$,
\begin{align*}
 v_f(t)&=2t(1-t)\bigl[361(1-t)^2+450t(1-t)+400t^2\bigr]\\
 &=\frac{1211}{8}+\frac{39}{2}u-450u^2-78u^3-622u^4.
\end{align*}
For $-1/2\le u\le0$, the linear term is nonpositive and $450+78u>0$. For $u\ge0$ drop the last two terms and maximize the quadratic at $u=13/600$. This gives $v_f(t)\le121269/800$.

Conditional on the treated set at $q$, each treated unit was independently present at $q/2$ with probability $1/2$. For zero, one or two treated auxiliary units at $q$, the conditional means of $H_{q/2}$ are $19$, $17$ and $69/4$. Hence
\[
 \E H_q(H_{q/2}-H_q)=60q(1-q)-55q^2=0.
\]
It follows from \eqref{eq:testcov} that the grid covariance matrix is
\[
 \begin{pmatrix} A&B/2\\ B/2&B\end{pmatrix},
 \qquad A=\frac{33584316}{279841},\quad B=\frac{42419784}{279841}.
\]
The off-diagonal value $B/2$ is useful because it makes the terminal-only rule best for this response. For weights $(a,b)$ the moment equation is $b=1/q-a/2$, giving
\[
 \risk(f;p^\Ch,w)=B/q^2+(A-B/4)a^2
      \ge \frac{1767491}{3174}.
\]

For the alternative schedule, $a=1/46$, $b=91/48$ satisfy $a/2+bq=1$. Since $R(1/2,q)=\sqrt{11/12}<45/47$, Lemma~\ref{lem:correlation} gives, uniformly in the competing response,
\[
 \risk\le v\left(a^2+b^2+2ab\,\frac{45}{47}\right)
       <\frac{69608}{125}<\frac{1767491}{3174}.\qedhere
\]
\end{proof}

The numerical gap here is small. It serves to decide an exact equality. The construction shows why checking a single shift in rates for a fixed response would be insufficient. Both schedules are tested against the same class, and the calculation even lets the competing schedule face a larger class.

\begin{example}[A cap only at measured rates]\label{ex:three}
Under the measured-rate restriction, $n=3$ suffices and one obtains a larger numerical difference. Take $q=4/5$, $v=136/125$ and $f=(z_1-z_2)(1+z_3)$. For $s\le t$ the auxiliary moment in \eqref{eq:testcov} is $1+2s+t$. At $(2/5,4/5)$ the covariance matrix and variance at exact weights $(a,5/4-a/2)$ are
\[
 \frac1{125}\begin{pmatrix}132&52\\52&136\end{pmatrix},\qquad
 \frac{953}{570}+\frac{114}{125}\left(a-\frac{10}{57}\right)^2.
\]
At $(16/25,4/5)$ use $(5/16,1)$. The correlation is $2/3$ and the upper bound is $19771/12000<953/570$. This witness has variance $168/125$ at $t=3/5$, so it does require the weaker cap. Theorem~\ref{thm:four} is the comparison for a class constrained across schedules.
\end{example}

\section{Sharpness under moving schedules}\label{sec:limit}

We prove Theorem~\ref{thm:value}. The upper bound is Lemma~\ref{lem:correlation}. The lower bound has two steps. First we use any finite auxiliary sample to test a candidate design. We then transfer every such test to the same limiting design.

\subsection{How a static response can align the signs}

Write $\DK(p,u)=u^\T K_p u$. The covariance representation in \eqref{eq:bridge} implies $\DK\ge0$ for every choice of rates, including repeated ones.

\begin{lemma}[Finite tests]\label{lem:test}
Let $f$ be as in \eqref{eq:test}, $b(t)=\E H_t$, $x_i=w_i b(p_i)$ and $Y_i=w_i(H_{p_i}-b(p_i))$. Then
\[
 \risk(f;p,w)=2\DK(p,x)+2\E\DK(p,Y)\ge2\DK(p,x).
\]
Suppose that for a fixed $(p,w)$ and number $C$ the following implication holds for every finite $m$, statistic $h$ and $v>1$.
\begin{equation}\label{eq:testimp}
 \sup_{t\in[0,1]} v_f(t)\le v
 \quad\Longrightarrow\quad
 2\DK\bigl(p,(w_i b(p_i))_i\bigr)\le v C.
\end{equation}
Then $P(p,w)\le C$.
\end{lemma}

\begin{proof}
The identity follows by inserting \eqref{eq:testcov} into the variance and centering the vector $(w_i H_{p_i})_i$. For the second claim choose $s:[0,1]\to[-1,1]$ continuous, with $w_i s(p_i)=|w_i|$ for every $i$. One may interpolate linearly between these values, assigning either sign at an unused rate, and extend constantly at the ends. Set
\[
 G(t)=\frac{s(t)}{\sqrt{2\max\{\eta,t(1-t)\}}},\qquad
 0<\eta\le\min_i p_i(1-p_i).
\]
At rate $t$, take $H_t=G(N_t/m)$ where $N_t$ counts the auxiliary units on treatment. This is a single function of the assignment. Under the marginal law $N_t\sim\operatorname{Bin}(m,t)$. Thus $\E H_t$ and $\E H_t^2$ are the Bernstein approximants to $G$ and $G^2$, converging uniformly by the classical theorem \cite{bernstein}. In particular, since $2t(1-t)G(t)^2\le1$, for every $v>1$ the premise of \eqref{eq:testimp} holds for all sufficiently large $m$.

Pass to the limit in its conclusion. At measured rates $w_iG(p_i)=|w_i|/(\sqrt2 D(p_i))$, so
\[
 P(p,w)=2\DK\bigl(p,(w_iG(p_i))_i\bigr)\le v C.
\]
Let $v$ decrease to one.
\end{proof}

For a fixed rule this proves sharpness directly. If its worst variance on $\Z_n$ is bounded by $C$ for every $n$, apply that bound to $f/\sqrt v$ and use the first part of the lemma. This gives \eqref{eq:testimp}. The worst variance on $\Z_n$ is nondecreasing in $n$ by ignoring extra units. The upper bound therefore proves the first limit for every intermediate class. The same signs and normalization would also be enough for a compact set of well-separated schedules. The unrestricted case requires more care.

\subsection{When observations approach each other}

\begin{lemma}[Compactness for bridge energy]\label{lem:compact}
Suppose $p^{(r)}$ is a sequence of $k$-round schedules at the same cap $q<1$ with weights $w^{(r)}\in\W_d(p^{(r)})$ and uniformly bounded bridge energy. There are a single subsequence, a $k$-round schedule $t$ and $u\in\W_d(t)$ such that, along that subsequence, every Lipschitz function $b$ on $[0,q]$ satisfies
\[
 \DK(t,(u_i b(t_i))_i)\ \le\
 \liminf_r\DK\bigl(p^{(r)},(w_i^{(r)} b(p_i^{(r)}))_i\bigr).
\]
If the original schedule is fixed, $t$ may be taken to be that same schedule.
\end{lemma}

\begin{proof}
In the next identities omit $r$. Write $a_i=p_i-p_{i-1}$ and $W_i=\sum_{j\ge i}w_j$. For a function $g$ with $g(0)=0$,
\begin{equation}\label{eq:summation}
 \sum_i w_i g(p_i)=\sum_i W_i\bigl(g(p_i)-g(p_{i-1})\bigr).
\end{equation}
Expanding $\min(p_i,p_j)$ in increments gives
\begin{equation}\label{eq:coercive}
 \DK(p,w)=\sum_i a_i W_i^2-\Big(\sum_i a_i W_i\Big)^2
          \ \ge\ (1-q)\sum_i a_iW_i^2 .
\end{equation}
The inequality is Cauchy--Schwarz and $\sum_i a_i=q$. This is the discrete increment representation for the triangular kernel, related to the transformations in \citet{dpz,dkz}.

Pass to a subsequence with all $p_i$ and $\sqrt{a_i}W_i$ convergent. Write $z_i$ for the limiting $p_i$ and $z_0=0$. On every positive limiting gap $W_i$ converges, say to $V_i$. On every vanishing gap and for $g$ Lipschitz, the corresponding term in \eqref{eq:summation} has magnitude at most
\[
 \operatorname{Lip}(g)\sqrt{a_i}\,\abs{\sqrt{a_i}W_i}\to0.
\]
Hence for every such $g$ vanishing at zero the limiting linear functional is
\[
 \sum_{i:z_i>z_{i-1}} V_i\bigl(g(z_i)-g(z_{i-1})\bigr).
\]
Collect coefficients at identical positive locations, discard the term at zero and retain $q$. Add unused rates with zero coefficient if needed to restore $k$ distinct positive rates. Call the resulting nodes and coefficients $t,u$. When the schedule is fixed, all gaps stay positive and we simply keep the original rates. The limiting functional is $\sum_i u_i g(t_i)$. Taking $g(x)=x^j$ preserves all the required moments.

To pass a quadratic bound, fix $b$ and write $y_j=u_j b(t_j)$. Positive semidefiniteness of $K$ on the union of old and new nodes gives
\[
 \DK\bigl(p,(w_i b(p_i))_i\bigr)
 \ \ge\ 2\sum_j y_j\sum_i w_i b(p_i) K(p_i,t_j)-\DK(t,y).
\]
For each $j$, $g(x)=b(x)K(x,t_j)$ is Lipschitz and vanishes at zero. Thus the right side converges to $\DK(t,y)$. All these tests use the same subsequence.
\end{proof}

\subsection{From finite tests to the limiting optimum}

\begin{proof}[Proof of Theorem~\ref{thm:value}, continued]
Consider either all schedules or one fixed grid. Let $C$ be the lower limit of the corresponding infimal worst variance on $\Z_n$. It is finite because we can use any one exact design and the correlation upper bound. Choose $n_r\to\infty$ and exact rules $(p^{(r)},w^{(r)})$ in the designated family with worst risk on $\Z_{n_r}$ at most $C+\ep_r$, where $\ep_r\to0$.

For $h=1$, \eqref{eq:test} uses only two bits, has variance $2t(1-t)\le1$ and tests the unmodulated bridge energy. The bound $2\DK(p^{(r)},w^{(r)})\le C+\ep_r$ therefore holds once $n_r\ge2$. Apply Lemma~\ref{lem:compact} to get one limiting rule $(t,u)$.

Fix any finite $h$ and $v>1$ satisfying the premise of \eqref{eq:testimp}. Its mean $b(x)=\E H_x$ is a polynomial in $x$, regardless of the size of its degree. It is Lipschitz on $[0,q]$. When $n_r\ge m+2$, pad $f/\sqrt v$ with unused units. The padded response belongs to $\Z_{n_r}$, so Lemma~\ref{lem:test} gives
\[
  2\DK\bigl(p^{(r)},(w_i^{(r)} b(p_i^{(r)}))_i\bigr)
       \le v(C+\ep_r).
\]
Lemma~\ref{lem:compact} gives \eqref{eq:testimp} for $(t,u)$. Because this works for every fixed finite $h$, Lemma~\ref{lem:test} yields $P(t,u)\le C$.

For clarity, let $L$ be the infimum of $P$ over the designated design family. The argument has shown $L\le P(t,u)\le C$. But the largest response class has worst variance bounded by $P$ at each rule, so its infimal worst variance is at most $L$ for every $n$. The inequalities force equality throughout and prove attainment. For any smaller threshold the infimum of the worst risks on $\Z_n$ is eventually above it. This proves the uniform lower statement and both remaining limits.
\end{proof}

\section{The value of another measurement}\label{sec:opt}

A new measurement can always be assigned weight zero. The CausalSmith research record \cite{csuniform} notes this weak comparison for the related coefficient problem when the extra rate is feasible. For the minimum in Theorem~\ref{thm:value} we can determine exactly when the gain is strict. Let $M_{d,k}(q)$ denote the minimum over schedules and weights.

\begin{theorem}[Strict gain from an extra round]\label{thm:more}
For $1\le d\le k$ and $0<q<1$,
\[
 M_{d,k+1}(q)<M_{d,k}(q)
 \quad\Longleftrightarrow\quad d\ge2\ \text{or}\ q>1/2.
\]
In the strict regime every minimizing rule uses all $k$ positive rounds with nonzero weights. There is a fixed $(k+1)$-round rule whose worst variance under the measured-rate cap is eventually strictly smaller than the infimal worst variance of all $k$-round rules tested on $\Z_n$.
\end{theorem}

The proof first isolates the special linear regime, then shows why an active interior rate benefits from a nearby additional rate. The strict gain concerns each fixed $k$ in the large-population limit. The argument does not establish a uniform improvement for $k$ increasing with $n$.

\subsection{The half-rollout threshold}

For noiseless linear potential outcomes, Cortez, Eichhorn and Yu \cite[extended version, Appendix~B, Theorem~10]{cey} show that an unbiased linear contrast of minimum variance uses only the first and last observations. At endpoints $0$ and $q$ their weights are $-1/q$ and $1/q$. We compute the worst variance under the cap on $[0,q]$. When only the mean is linear, the endpoint rule remains minimax for $q\le1/2$. For $q>1/2$, measuring at $1/2$ as well as $q$ strictly improves on the endpoint rule in the limiting criterion.

\begin{proposition}[Additivity and low caps]\label{prop:linear}
Suppose $d=1$, $n\ge1$, and require $v_f(t)\le1$ throughout $[0,q]$.
For additive responses $f(z)=a+\sum_l b_l z_l$, every grid has the same minimax variance
\[
 \frac{1-q}{q\,t_*(1-t_*)},\qquad t_*=\min(q,1/2).
\]
When $q\le1/2$ the value $1/q^2$ also holds for the full mean-degree-one class on every grid, even under the measured-rate cap. When $q>1/2$ and $k\ge2$, some design has $P(p,w)<1/q^2$.
\end{proposition}

\begin{proof}
For additive responses, the covariance at $s,t$ is $K(s,t)\sum_l b_l^2$ by independence between units. The largest permitted $\sum_l b_l^2$ is $1/(t_*(1-t_*))$, attained using only one bit. Every exact linear rule satisfies
\[
 \DK(p,w)\ \ge\ \frac{1-q}{q}.
\]
Indeed, in \eqref{eq:coercive}, $\sum_i a_iW_i=\sum_i p_iw_i=1$ and $\sum_i a_i W_i^2\ge1/q$. The terminal-only rule $w_k=1/q$ attains equality. This proves the first assertion.

If $q\le1/2$, the additive witness $z_1/\sqrt{q(1-q)}$ gives the matching lower bound $1/q^2$ even under the cap throughout $[0,q]$. The terminal-only rule attains the upper bound under just the measured cap, regardless of interference. For $n\ge2$ one can also use $(z_1-z_2)/\sqrt{2q(1-q)}$ as a zero-mean witness with the same through-$q$ cap. Since $\F_n(q)$ has constant value $1/q^2$ for every $n\ge1$, Theorem~\ref{thm:value} forces $\min_{u\in\W_1(p)}P(p,u)=1/q^2$ and therefore gives the same limiting value for every intermediate class in \eqref{eq:classes}, including $\Z_n$.

If $q>1/2$, let $s=\sqrt{q(1-q)}=qR(1/2,q)$ and take
\[
 p_i=1/2,\quad p_k=q,\qquad
 w_i=a=1/2-s,\quad w_k=(1-a/2)/q.
\]
The other rates can be chosen freely with weight zero. Both displayed weights are positive and
\[
 q^2 P(p,w)=1-a^2(2-q^2-1/4+s)<1.
\]
This is a strict improvement over the terminal-only value of the limiting criterion.
\end{proof}

\subsection{Splitting an active rate}

Call a rate \emph{active} if its weight is nonzero. The next variation preserves the moment equations exactly. It is related to directional derivatives in optimal design with correlated errors \cite[\S3]{dpz13}. In log-odds coordinates the correlation is an exponential kernel \cite[p.~2]{barczy}, for which the absence of interior atoms in continuous positive-mass energy minimization provides another comparison \cite[Corollary~1]{alfonsi}. Here the weights can have either sign, absolute values enter the energy, and the number of rates is fixed in advance.

\begin{lemma}[Insertion and unused rates]\label{lem:inactive}
Let $S$ index the active rates of an exact rule $(p,w)$.
\begin{enumerate}[label=(\roman*)]
\item If an active rate $p_a$ is less than $q$, one may retain every old rate and add a distinct rate arbitrarily close to $p_a$ so as to decrease $P$ strictly. If there is an unused interior rate, it may instead be moved to the new location.
\item If the weight at $q$ vanishes, the rule can be improved with the same number of rates.
\item For $d\ge2$ an active interior rate is necessary. Consequently every rule with an unused rate can be improved at fixed $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first note that $\abs S\ge d$. Otherwise the polynomial $x\prod_{i\in S}(x-p_i)$ has degree at most $d$, vanishes at zero and at all active nodes, and is positive at one, contradicting exactness. In particular at least one interior rate is active for $d\ge2$.

For (i), set $\sigma_i=\sgn(w_i)$ on $S$ and define the potential
\[
 F(x)=\sum_{j\in S}|w_j|R(x,p_j).
\]
Use cardinal polynomials for the active nodes and zero,
\[
 L_i(x)=\frac{x}{p_i}\prod_{\substack{j\in S\\j\ne i}}
                          \frac{x-p_j}{p_i-p_j},\qquad i\in S.
\]
Since $\sum_{i\in S}L_i(x)p_i^j=x^j$ for $1\le j\le d$, we may add weight $\lambda\sigma_a$ at $x$ and replace $w_i$ by $w_i-\lambda\sigma_a L_i(x)$ without disturbing any moment. For fixed $x$ and small $\lambda>0$ all old active signs remain unchanged. Half the right derivative of $P$ at $\lambda=0$ is
\[
 F(x)-B(x),\qquad
 B(x)=\sigma_a\sum_{i\in S}L_i(x)\sigma_i F(p_i).
\]
This difference vanishes at $z=p_a$. Multiplying by $D(x)>0$ gives
\begin{equation}\label{eq:corner}
 \sum_{j\in S}\frac{|w_j|}{D(p_j)}
             \bigl(\min(x,p_j)-x p_j\bigr)-D(x)B(x).
\end{equation}
For each minimum select an affine branch that agrees at $z$. At $j=a$ either selection works. The two resulting smooth upper bounds both vanish at $z$ and differ by $|w_a|(x-z)/D(z)$, so their derivatives there are distinct. If \eqref{eq:corner} were nonnegative on a neighborhood of $z$, both bounds would have a local minimum there, a contradiction. We can therefore choose a fresh $x$ arbitrarily close to $z$ with negative derivative in $\lambda$, and then take $\lambda>0$ small enough for strict improvement. We may sort the resulting rates and weights jointly.

For (ii), keep the inactive endpoint fixed. Choose $r>0$ small and use $h(x)=1-r+rx$. At every earlier rate make the changes
\[
 p_i\longmapsto p_i/h(p_i),\qquad
 w_i\longmapsto w_i h(p_i)^d .
\]
The order is preserved and for small $r$ all these rates remain below $q$. Exactness follows by applying the original rule to $x^j h(x)^{d-j}$ for $1\le j\le d$. This polynomial vanishes at zero and equals one at one. The odds $p_i/(1-p_i)$ are multiplied by the same factor $1/(1-r)$, so $R$ between any two moved rates stays unchanged. Each nonzero absolute coefficient strictly decreases, and correlations between positive rates are positive. This gives the strict improvement. Together with the initial observation this proves (iii) as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:more}]
Choose a minimizing $k$-round design by Theorem~\ref{thm:value}. For $d\ge2$, Lemma~\ref{lem:inactive} rules out unused rates and gives a strict improvement with one more rate.

For $d=1$ and $q>1/2$, the only possible rule with no active interior rate uses the terminal measurement alone. For $k=1$ that rule is compulsory and the strict improvement with $k+1$ rates follows from Proposition~\ref{prop:linear}. For $k\ge2$ that proposition precludes a terminal-only minimizer. Thus the same insertion argument applies. For $d=1$ and $q\le1/2$, Proposition~\ref{prop:linear} gives equality for every $k$.

In each strict case, choose a constant strictly between the two minima. The improving design can be taken to attain the lower minimum, so it obeys that bound at every $n$. The last assertion of Theorem~\ref{thm:value} forces every rule with $k$ measurements above the chosen constant for all sufficiently large populations.
\end{proof}

\section{A perturbation of the shifted grid}\label{sec:odd}

Having excluded unused rates in the improving regime, it remains to handle a grid on which every coefficient is nonzero. We need bounds on a polynomial only at selected rates. The next lemma explains the factor of two in the round count.

\begin{lemma}[First odd node]\label{lem:odd}
Let $k\ge2d$, $d\ge1$ and $0<q<1$. Write
\[
 \theta_j=\frac{(2j+1)\pi}{2k},\qquad
 y_j=\sin^2\theta_j,\qquad
 \rho(t)=\sqrt{t(1-qt)}.
\]
Suppose $Q$ is a real polynomial of degree less than $d$ and $G(t)=\rho(t)Q(t)$ obeys
$G(y_0)>0$ and $|G(y_j)|\le G(y_0)$ for $0\le j<d$. Then $G'(y_0)>0$.
\end{lemma}

The endpoint derivative comparison below is a classical interpolation argument. See Duffin and Schaeffer \cite{duffin}, Shadrin \cite{shadrin} and especially \citet[p.~84, (2.11)--(2.12)]{nikolov}. A closely related example appears in the multigrid argument~\citep[Theorem~1, first proof]{huebner}, where shifted sine-squared nodes and alternating signs enter a continuous weighted extremal problem for multigrid smoothing. Here the data are discrete, with a square-root quadratic weight and possibly fewer than $\lfloor k/2\rfloor$ bounded samples.

\begin{proof}
For $0<r\le1$ set
\[
 S_r(Q,t)=2t(1-rt)Q'(t)+(1-2rt)Q(t).
\]
The sign of $G'(y_0)$ is that of $S_q(Q,y_0)$. First reduce to a weak inequality for $r=1$. The ratio $(1-t)/(1-qt)$ decreases in $t$, so the sample conditions hold with $\rho$ replaced by $\sqrt{t(1-t)}$.

Let $m=\lfloor k/2\rfloor$. To prove $S_1(Q,y_0)\ge0$, it suffices to treat $d=m$. Indeed, if $d<m$, multiply $Q(t)$ by $y_d-t$. The new polynomial has degree below $d+1$, acquires a zero at $y_d$ and still satisfies the earlier sample inequalities because $0<y_d-y_j\le y_d-y_0$ for $j<d$. At $y_0$ its $S_1$ equals
\[
 (y_d-y_0)S_1(Q,y_0)-2y_0(1-y_0)Q(y_0).
\]
The last subtracted term is positive. Iteration therefore reduces the claim to $m$ samples.

Set $x_j=\cos\theta_j$ for $0\le j<k$, $A(X)=XQ(1-X^2)$ and $B=U_{k-1}$, the Chebyshev polynomial of the second kind. Both degrees are below $k$. With $\alpha=\sin\theta_0 A(x_0)>0$, reflection across zero gives
\[
 \abs{\sin\theta_j A(x_j)}\le\alpha\qquad(0\le j<k).
\]
At a middle knot for odd $k$ this follows from $A(0)=0$. Since $B(x_j)\sin\theta_j=(-1)^j$ \cite[\S18.5]{dlmf}, the polynomial $J=\alpha B-A$ vanishes at $x_0$ and $(-1)^j J(x_j)\ge0$ at every knot.

For the decreasing knots $x_0>\cdots>x_{k-1}$, the cardinal polynomial $\ell_j$ has
\[
 \ell_j'(x_0)=\frac{\prod_{i\ne0,j}(x_0-x_i)}
                         {\prod_{i\ne j}(x_j-x_i)}
 \quad(j>0),
\]
with sign $(-1)^j$. Interpolating $J$ gives $J'(x_0)\ge0$.

Differentiating $\sin\theta\,B(\cos\theta)=\sin(k\theta)$ at $\theta_0$ gives $y_0 B'(x_0)=x_0 B(x_0)$. It follows that
\[
 S_1(Q,y_0)=x_0 A(x_0)-y_0 A'(x_0)=y_0J'(x_0)\ge0.
\]
Returning to the original polynomial and using $Q(y_0)>0$ now yields
\[
 (1-y_0)S_q(Q,y_0)
 =(1-qy_0)S_1(Q,y_0)+y_0(1-q)Q(y_0)>0 .
\]
\end{proof}

\begin{lemma}[Moving only the first rate]\label{lem:active}
Suppose $k\ge2d$ and $w\in\W_d(p^\Ch)$ has nonzero coefficients on the first $d$ odd-numbered positive rounds $1,3,\ldots,2d-1$. There is an exact rule with strictly smaller $P$ obtained by moving only the first positive rate an arbitrarily small distance to the right and adjusting weights only on those $d$ rounds.
\end{lemma}

\begin{proof}
Normalize $z_i=p_i^\Ch/q$ and let $u_i=w_i z_i$. With $\rho$ as above, define
\[
 h_i=\frac{|u_i|}{\rho(z_i)},\qquad
 L(x,y)=\frac1{\max(x,y)}-q,\qquad
 F_i=\sum_j L(z_i,z_j)h_j.
\]
Direct substitution in \eqref{eq:corr} gives
\begin{equation}\label{eq:transform}
 P=\sum_{i,j}h_i h_j L(z_i,z_j),\qquad
 \sum_i u_i z_i^r=q^{-(r+1)},\quad 0\le r<d .
\end{equation}
In particular $F_1\ge F_2\ge\cdots\ge F_k>0$ by monotonicity and positivity of $L$.

Let $S=\{1,3,\ldots,2d-1\}$ and $\ell_i$ be the cardinal polynomials on $(z_i)_{i\in S}$. Write $\sigma_i=\sgn(u_i)$ for $i\in S$. The polynomial
\[
 Q(t)=\sigma_1\sum_{i\in S}\sigma_i
              \frac{F_i}{\rho(z_i)}\ell_i(t)
\]
fulfills Lemma~\ref{lem:odd}, because $z_{2j+1}=y_j$ and
$|\rho(z_i)Q(z_i)|=F_i$ on these nodes. In particular $G=\rho Q$ has $G'(z_1)>0$ and $G(z_1)=F_1$.

Vary $z_1$ to $x$ near $z_1$. Denote the new rates by $z_i(x)$, and set
\[
 u_1(x)=\frac{u_1}{\ell_1(x)},\qquad
 u_i(x)=u_i-u_1(x)\ell_i(x)\quad (i\in S,\ i\ne1).
\]
Other coefficients are unchanged. Interpolation of $t^r$ for $0\le r<d$ shows that these changes preserve all equations in \eqref{eq:transform}. Use the new weights $u_i(x)/z_i(x)$. The active signs persist in a neighborhood, so $h_i(x)=|u_i(x)|/\rho(z_i(x))$ are differentiable there and
\[
 \sum_i F_i\bigl(h_i(x)-h_i\bigr)
 =\frac{|u_1|}{\rho(x)\ell_1(x)}\bigl(F_1-G(x)\bigr).
\]
This expression has negative derivative at $z_1$. Therefore the quadratic form in $h(x)$ with the \emph{old} matrix $L$ has negative derivative there as well, by symmetry. Increasing $z_1$ without reaching $z_2$ changes only the first diagonal entry of the matrix, decreasing it. The true criterion thus decreases strictly for all sufficiently small positive changes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Take a minimizing weight vector for $p^\Ch$ in Theorem~\ref{thm:value}. In the strict regime an unused rate makes the rule improvable by the argument for Theorem~\ref{thm:more}. If all rates are active, Lemma~\ref{lem:active} gives a strict improvement. Thus the best fixed-grid value is strictly larger than the minimum over schedules. Apply Theorem~\ref{thm:value} with any threshold strictly between them, using the globally minimizing rule for the upper bound. Proposition~\ref{prop:linear} proves the low-cap case.
\end{proof}

\section{Scope and verification}\label{sec:scope}

The relevant distinction is how much of the response is constrained. For additive outcomes no exact linear rule can lower the worst variance below that of the terminal measurement alone under our common cap. With the same linear \emph{mean} but unrestricted interactions, the auxiliary treatment count can approximate a function of the rate. That permits a single response to realize the signs of a prescribed weight vector. Uniformity over designs instead comes from the bridge-energy bound, which controls signed weights only through their action on sufficiently regular functions. This explains why collapsing two measurement rates cannot defeat the limiting criterion.

The optimization in Theorem~\ref{thm:value} uses $k$ rates and $k$ weights, regardless of population size. For fixed rates the objective is convex in $w$. Indeed $R_p$ is positive semidefinite with nonnegative entries, so $h^\T R_p h$ is convex and coordinatewise nondecreasing for $h\ge0$. One may therefore minimize this quadratic form subject to $h\ge w$, $h\ge-w$ and the moment equations. Joint optimization over locations remains a separate problem. Our results give neither a general algorithm for that problem nor a population threshold for the two asymptotic strict comparisons.

The nested experiment is essential. The conclusions need not carry over to independently reassigned rounds, fixed treated counts, measurement error or a restriction on every unit's interaction order. In particular, the high-order test in \eqref{eq:test} would usually be excluded by an individual-degree constraint. The limiting theorem keeps both $d$ and $k$ fixed. The finite disproof does not rely on that asymptotic argument.

\paragraph{Formal verification.}
The Lean development represents independent activation times by finite product masses. It verifies the joint law, the contrast mean and variance, both finite comparisons, the covariance inequality, the bridge compactness argument, and the design perturbations. The main limit statements are expressed as variance thresholds. For every proposed bound, the formal proof relates approximation at arbitrarily large sizes on the smaller class to a single rule that works for all sizes on the larger class. It also proves attainment, uniform lower witnesses for every smaller bound, and the eventual strict gaps. The conversion from those threshold statements to the displayed limits of infima and suprema is given in the text. The polynomial comparison uses root division and the intermediate value theorem for the alternating-sign step in Lean. The printed proof uses cardinal derivatives.

The formal proof uses Mathlib's Bernstein approximation and Tietze extension to construct bounded profile tests, together with its Lagrange and Chebyshev libraries \cite{mathlib}. Tan's CausalSmith formalization \cite{cslean} supplies the question and notation. The nested law and its minimax argument are proved separately here.

\paragraph{Use of AI.}
The original question and related calculations come from the CausalSmith working paper and research archive \cite{cs,csuniform}. Tan and Syrgkanis \cite{tan} describe the system. Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed to the research, including the finite examples, general argument, literature review, Lean proofs, computational checks and manuscript drafting under the author's direction.

\clearpage
\setlength{\bibsep}{4pt}

\end{document}